\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}

\newcommand{\av}[1]{\langle #1\rangle}
\title{Least prime factors near the end of a tuple sieve in short intervals}
\author{Hugejile Liang}\date{}
\begin{document}
\maketitle
\begin{abstract}
For a fixed admissible tuple of $r$ linear forms with common leading coefficient, we bound the number of positions first removed by primes in a prescribed band. In every interval of length $H\ge X^{1/3+\varepsilon}$ near $X$, a fixed multiplicative band near $\sqrt X$ removes $O(H/(\log X)^{r+1})$ positions. The estimate is uniform in the logarithmic width, up to a power-saving error. We obtain it by counting divisors in a hyperbolic strip and sieving both factors together with the remaining shifts. At a shallower sieve level we also prove a lower bound for a count of marked divisors that allows repeated contributions from one position. For twin centres we show how differencing a normalized count amplifies the error in the second factorial moment compared with direct counting. We also treat the moving triple $x,x+2,N-x$ on central intervals for common prime summands of adjacent even integers.
\end{abstract}
{\small\noindent\textit{2010 Mathematics Subject Classification.} 11N25, 11N36.\par
\noindent\textit{Keywords.} least prime factor, short intervals, divisor sums, tuple sieve.\par
\noindent\textit{Short title.} Least prime factors in short intervals.\par}
\section{From surviving positions to prime tuples}
Fix $m\ge1$ and a nonempty finite set $A\subset\mathbb Z$ of size $r$. Suppose that $(a,m)=1$ for $a\in A$ and that $\nu_q=|A\bmod q|<q$ for every prime $q\nmid m$. For $X<n\le X+H$ put
\[
 F(n)=\prod_{a\in A}(mn+a),\qquad P(n)=P^-(F(n)),\qquad
 S(z)=\#\{X<n\le X+H:P(n)>z\},
\]
where $P^-$ denotes the least prime factor. Write $T$ for the number of such $n$ with all $mn+a$ prime, and put $Z=\sqrt{m(X+H)+\max A}$. For large $X$ and $H\le X$, every individual form exceeds $Z$, so $S(Z)=T$. All logarithms are natural. The exact least-factor decomposition is
\begin{equation}\label{decomp}
 S(y)-S(z)=\sum_{y<p\le z}\#\{X<n\le X+H:P(n)=p\} \qquad(y\le z).
\end{equation}
The prime $p$ in this identity is unique, even if several forms attain the same minimum. Our objective is uniform control of the positive sum in \eqref{decomp} when the upper endpoint is close to $Z$.

\begin{theorem}\label{band}
Fix $0<\varepsilon<2/3$ and $0<\sigma<1/2$. Let $X^{1/3+\varepsilon}\le H\le X$ and $X^\sigma\le y\le z\le Z$. For some $\eta>0$ depending only on $\varepsilon,\sigma$,
\begin{equation}\label{bandbound}
 0\le S(y)-S(z)\ll \frac{H\log(z/y)}{(\log X)^{r+1}}+H X^{-\eta}.
\end{equation}
The constants may depend on $m,A,\varepsilon,\sigma$. In particular, uniformly for $0\le t\le \log(Z/X^\sigma)$,
\begin{equation}\label{endbound}
 S(Ze^{-t})=T+O\left(\frac{Ht}{(\log X)^{r+1}}+HX^{-\eta}\right).
\end{equation}
\end{theorem}

The estimate counts the first removing prime only. Upper bounds on the two survivor counts separately lose the factor $\log(z/y)$. The power error may dominate for $\log(z/y)\le X^{-\eta}(\log X)^{r+1}$. The lower estimate below concerns marked divisors at a shallower cutoff. A divisor in the band can be marked even if a smaller prime has already removed the position. Results on almost primes in almost all intervals, such as \cite{MT}, allow an exceptional set of origins.

For example, if $m=6$ and $A=\{-1,1\}$, taking $H\asymp\sqrt X$ and any fixed $t>0$ bounds the number of composite survivors by $O_t(H/\log^3 X)$ in \emph{each} interval. This is an absolute bound. It does not control the fraction of survivors that are composite without a separate lower bound for $S$. For a moving cutoff $y=X^{1/2-o(1)}\le Z$, the same comparison gives $S(y)-T=o(H/\log^r X)$. A lower bound of order $H/\log^r X$ at such a cutoff would already imply the same order for prime tuples.

\paragraph{Method and context.}
The decomposition \eqref{decomp} is the elementary partition underlying Buchstab's identity. For a fixed prime $p$ near $\sqrt X$, the interval for $(mn+a)/p$ can have bounded length when $H\asymp\sqrt X$. A separate sieve on each of these intervals need not yield a logarithmic saving. We count all candidate factorizations together, allowing both factors to vary. The proof uses the standard second derivative estimate for exponential sums~\cite{GK}, the Erd\H{o}s--Tur\'an inequality~\cite{KN} and the fundamental lemma of sieve theory~\cite{FI,DH}. The power $1/3$ here comes from a classical divisor-problem estimate, with no claim of optimality. Work on almost primes in short intervals, for example~\cite{Ter}, studies different questions including existence in almost all intervals. Here we require an upper bound in every interval and impose simultaneous conditions on the other shifts.

\section{Divisors in a hyperbolic strip}
For $a\in A$ and $X^\sigma\le y\le z\le Z$, let
\begin{equation}\label{marked}
 B_a(y,z;w)=\sum_{\substack{X<n\le X+H\\P(n)>w}}
                  \sum_{\substack{u\mid mn+a\\ y<u\le z}}1.
\end{equation}
Ford~\cite{Ford} counts rough integers with a divisor in a given interval. Here the variable itself lies in an arbitrary short interval, several translates must survive, and the marked sum retains the divisor multiplicity. A single position can contribute more than once. For instance, if a branch equals $pq$ with $w<p\le y<q\le z$ and all other branches survive at $w$, the mark $q$ contributes here even though $p$ removes the position before the band. Take $m=1$, $A=\{0\}$, $X=H=10^4$, $w=10$, $y=102$, $z=110$. Then $10403=101\cdot103$ contributes the mark 103 although 101 removes it before the band. The marked count includes composite divisors as well. Define
\[
 \rho(w)=\prod_{\substack{q\le w\\q\nmid m}}(1-\nu_q/q),\quad
 V(w)=\prod_{q\le w}(1-1/q),\quad \ell=\log(z/y).
\]
We first control the distribution of $(u,v)$ with $uv=mn+a$ in residue classes. Estimates below refer to the same range of $H$ as Theorem~\ref{band}.

\begin{lemma}\label{strip}
Let $D\ge1$ be an integer. For any classes $i,j\bmod D$, the number of positive pairs with $u\equiv i$, $v\equiv j\pmod D$,
\[
 y<u\le z,\qquad mX+a<uv\le m(X+H)+a,
\]
is
\begin{equation}\label{stripcount}
 \frac{mH\ell}{D^2}+O\left(X^{1/3}\log(2X)+\frac{H}{Dy}\right).
\end{equation}
\end{lemma}
\begin{proof}
For each eligible $u$, subtract the floors of $(W/u-j)/D$ at $W=m(X+H)+a$ and $W=mX+a$. The linear parts give the main term in \eqref{stripcount}, with error $O(H/(Dy))$, since partial summation gives $\sum_{y<u\le z,\ u\equiv i\bmod D}1/u=\ell/D+O(1/y)$. For either endpoint the remaining sum has summand $\psi((W/u-j)/D)$, where $\psi(x)=\{x\}-1/2$ including at integers.

Split into $O(\log(2X))$ subintervals contained in $(P,2P]$, $P\ll\sqrt X$. If $P\le X^{1/3}$ or $D>P$, trivial counting costs $O(X^{1/3})$ per piece. Otherwise parameterize $u=i+Dk$ and set $f(k)=(W/(i+Dk)-j)/D$. We have $|f''(k)|\asymp XD/P^3$. For $J\ge1$, the discrepancy inequality applied to the fractional parts, integrated over the threshold, gives
\[
 \left|\sum_k\psi(f(k))\right|\ll\frac{P}{DJ}+
 \sum_{h=1}^J\frac1h\left|\sum_k \exp(2\pi\mathrm i h f(k))\right|.
\]
The second derivative estimate bounds the right side by
\[
 \ll\frac{P}{DJ}+\sqrt{\frac{XJ}{PD}}+\sqrt{\frac{P^3}{XD}}.
\]
Indeed the inner sum is $O((P/D)\sqrt{hXD/P^3}+\sqrt{P^3/(hXD)})$. Taking $J=\lfloor P/X^{1/3}\rfloor$ gives $O(X^{1/3})$ uniformly, also for incomplete pieces. Summing the pieces proves \eqref{stripcount}.
\end{proof}

\begin{theorem}[A divisor count at a shallower level]\label{shallow}
In the range of Theorem~\ref{band}, there are constants $\delta,\eta>0$, with $\delta<\sigma$, such that, uniformly for $2\le w\le X^\delta$,
\begin{equation}\label{twoside}
 c_1 H\ell\rho(w)V(w)-O(HX^{-\eta})\le B_a(y,z;w)
 \le c_2 H\ell\rho(w)V(w)+O(HX^{-\eta})
\end{equation}
for fixed $c_1,c_2>0$. If $w\to\infty$, $\log w=o(\log X)$ and $\ell\ge X^{-\eta/2}$, then
\begin{equation}\label{asymp}
 B_a(y,z;w)\sim H\ell\rho(w)V(w).
\end{equation}
One may take $\eta=\min(\varepsilon,\sigma)/4$ in this theorem and Theorem~\ref{band}.
\end{theorem}
\begin{proof}
Impose $uv\equiv a\pmod m$ and sieve the product $\prod_{b\in A}(uv+b-a)$. There are $\varphi(m)$ allowed pairs modulo $m$, since $a$ is a unit. For $q\nmid m$, exactly $\nu_q$ product residues are forbidden, including zero. Each allowed residue has $q-1$ representations, so the forbidden proportion $g(q)$ satisfies
\begin{equation}\label{density}
 1-g(q)=(1-1/q)(1-\nu_q/q).
\end{equation}
In particular $0<g(q)<1$ and $g(q)=(r+1)/q+O(q^{-2})$ outside a fixed finite set. Extend $g$ multiplicatively on squarefree integers coprime to $m$.

For such $d$, require that every $q\mid d$ divide the product being sieved. There are $\varphi(m)d^2g(d)$ pairs of classes modulo $md$. By Lemma~\ref{strip} the count is
\[
 \frac{\varphi(m)}m H\ell g(d)+R_d,\qquad
 |R_d|\ll d^2\left(X^{1/3}\log(2X)+HX^{-\sigma}\right).
\]
Put $a_0=\min(\varepsilon,\sigma)$ and $D_0=X^{a_0/10}$. Summing over $d\le D_0$ gives $\sum |R_d|\ll H D_0^3 X^{-a_0}\log(2X)\ll HX^{-a_0/2}$. This estimate is uniform even when the main term is small.

The fundamental lemma in fixed dimension gives upper and lower weights of absolute value at most one supported on squarefree $d\le D_0$ built from the sieving primes up to $w$. Their main sums are $\prod_{q\le w,\ q\nmid m}(1-g(q))$ times $1+o_{s\to\infty}(1)$, uniformly for $s=\log D_0/\log w$ sufficiently large. The dimension condition follows from \eqref{density} and Mertens' formula, since interval products of $(1-g(q))^{-1}$ for $v<q\le w$ are at most $(\log w/\log v)^{r+1}(1+O(1/\log v))$ for $2\le v\le w$. One can sieve finitely many small primes separately. Choose $\delta$ so that $s$ is always sufficiently large for the two relative errors to be at most $1/2$. For $w$ beyond the prime factors of $m$, the factor $\varphi(m)/m$ completes the missing factors of $V(w)$ exactly. For bounded $w$ the ratio stays between positive constants. This proves \eqref{twoside}. In \eqref{asymp} we have $s\to\infty$ and $\rho(w)V(w)\asymp(\log w)^{-r-1}$, so the additive error is negligible.
\end{proof}

\paragraph{Proof of Theorem~\ref{band}.}
Take $w=X^\delta<y$. A position counted on the left of \eqref{bandbound} survives at $w$ and has a prime divisor in $(y,z]$ on at least one branch. Thus its contribution is covered by $\sum_{a\in A}B_a(y,z;w)$. The upper bound in \eqref{twoside} proves \eqref{bandbound}. Setting $z=Z$ proves \eqref{endbound}. \hfill$\square$

\paragraph{A distinction in the lower bound.}
For $w=X^\delta$ and $\ell\ge X^{-\eta/2}$ the number of distinct surviving positions with a divisor in $(y,z]$ on a specified branch is $\asymp H\ell/(\log X)^{r+1}$. Indeed the number of prime factors of that branch counted with multiplicity is at most $2/\delta$ for large $X$, so its divisor count is bounded by $2^{2/\delta}$. Each marked position has a composite branch since $u\le Z<mn+a$. This lower bound concerns survivors at the shallower cutoff. It does not assert that they survive to $y$ or that the marked divisor is their least prime factor.

\section{Changes in the last band for twin centres}
Set $m=6$, $A=\{-1,1\}$. In this section take $X=n$, $H=L$ with $L$ an integer, and average over $n$ in
\[
 \mathcal I_L=[L^2,\lfloor4L^2/3\rfloor]\cap\mathbb Z.
\]
Use $\av{\cdot}$ for this average. Write $S_n(z)$ and $T_n$ for the two counts, and set
\[
 Z_n=\sqrt{6(n+L)+1},\quad Z_*=\max_{n\in\mathcal I_L} Z_n,\quad z_t=Z_*e^{-t}.
\]
For $t\ge0$ define the raw excess in the count of pairs of centres by
\begin{equation}\label{excess}
 E(t)=\av{\binom{S_n(z_t)}2-\binom{T_n}2}.
\end{equation}
Here the pair is an unordered pair of distinct centres, each itself representing two candidate primes. When the next prime $p$ removes $d_p$ out of $s_p$ centres present immediately before it, the loss in this statistic is exactly
\begin{equation}\label{loss}
 \binom{s_p}2-\binom{s_p-d_p}2=d_p(s_p-1)-\binom{d_p}2.
\end{equation}
Summation over $z_t<p\le Z_*$ and averaging give \eqref{excess}. The subtraction in \eqref{loss} prevents double counting two centres removed at the same prime.

\begin{theorem}[Endpoint estimate]\label{quadratic}
Fix $B,t_0>0$. Uniformly for $(\log L)^{-B}\le t\le t_0$,
\begin{align}
 0\le S_n(z_t)-T_n &\ll \frac{tL}{\log^3 L}\quad(n\in\mathcal I_L),\label{point}\\
 0\le \av{S_n(z_t)-T_n} &\ll \frac{t^2 L}{\log^3 L},\qquad
 0\le E(t)\ll\frac{t^2 L^2}{\log^5 L}.\label{quad}
\end{align}
If $Y_z(n)=\rho(z)^{-2}\binom{S_n(z)}2$ and $R(z)=\rho(z)^{-2}$, the following comparison uses two cutoffs strictly below $Z_*$:
\begin{equation}\label{recover}
 \frac{\log^4 L}{L^2}\frac{\av{Y_{z_t}-Y_{z_{2t}}}}{R(z_t)-R(z_{2t})}
 =\frac{\log^4 L}{L^2}\av{\binom{T_n}2}+O(t).
\end{equation}
\end{theorem}
\begin{proof}
If $z_t\ge Z_n$, there is no excess. Otherwise use Theorem~\ref{band} with $X=n$, $\varepsilon=1/12$, $\sigma=1/4$, $y=z_t$ and $z=Z_n$. Since $\log(Z_n/z_t)\le t$ and the power saving absorbs any fixed logarithmic loss, this gives \eqref{point}. Moreover $Z_n>z_t$ implies
\[
 6(\max\mathcal I_L-n)<Z_*^2(1-e^{-2t})\ll t L^2.
\]
Only an $O(t)$ fraction of origins can therefore contribute. This proves the first bound in \eqref{quad}. The ordinary upper bound sieve gives $S_n(z_t)\ll L/\log^2 L$ uniformly. Indeed, sieve just to $L^\delta$ for small fixed $\delta>0$. For squarefree $d$ coprime to six the divisibility count is $L2^{\omega(d)}/d+O(2^{\omega(d)})$. The total remainder to level $L^{1/2}$ is $O(L^{1/2}\log L)$, and the dimension is two. The fundamental lemma applies as in Theorem~\ref{shallow}. Multiplying the first estimate in \eqref{quad} by this upper bound proves the second.

For the two cutoffs, the prime number theorem with logarithmic savings and partial summation give, uniformly in the specified range,
\[
 \log\frac{R(z_t)}{R(z_{2t})}=4\sum_{z_{2t}<p\le z_t}\frac1p+O_{t_0}(1/L)
 =(4+o(1))\frac{t}{\log L}.
\]
Indeed the integral is $\log(\log z_t/\log z_{2t})$, and the error in the prime sum is $O_{B,t_0}((\log L)^{-B-2})$. In particular the denominator is positive for sufficiently large $L$. Subtracting the raw twin moment from the unscaled quotient in \eqref{recover} gives exactly
\[
 \frac{R(z_t) E(t)-R(z_{2t})E(2t)}{R(z_t)-R(z_{2t})}.
\]
Use \eqref{quad} with upper endpoint $2t_0$ and bound the amplification by $O((\log L)/t)$. This proves \eqref{recover}.
\end{proof}

\paragraph{What this comparison can resolve.}
A direct count at $z_t$ already estimates the raw pair moment with scaled error $O(t^2/\log L)$ by \eqref{quad}. The quotient \eqref{recover} instead explains how the change in the normalized statistic separates from actual removals. When $t=o(1)$ in the stated range its scaled error tends to zero. Neither estimate supplies positivity. For example, put $U_n=T_n\log^2 L/L$. We have $0\le U_n\ll1$ and
\[
 \frac{\log^4 L}{L^2}\av{\binom{T_n}2}=\tfrac12\av{U_n^2}+o(1),\qquad
 \av{U_n}^2\le\av{U_n^2}\ll\av{U_n}.
\]
Counting how many windows contain each centre gives
\[
 \av{U_n}=\frac{\log^2 L}{|\mathcal I_L|}\#\{j\in\mathcal I_L:6j-1,6j+1\text{ prime}\}+O(\log^2 L/L).
\]
Thus a positive lower limit for the left side of \eqref{recover} along any such $t=t(L)\to0$ is equivalent to a lower bound of order $L^2/\log^2 L$ for the number of twin centres on these blocks. We prove neither assertion.

\section{Two reflection axes and a moving triple}\label{axes}
For even $N$ put $R_N(x)=N-x$ on the integers. Then $R_{N+2}R_N(x)=x+2$. On the circle modulo $N$ these are reflections across the axes through ticks zero and one, respectively. We impose primality before reduction to avoid wraparound. Write
\[
 \mathcal G_N=\{p:\ p, N-p\text{ are prime}\},\qquad C(N)=|\mathcal G_N\cap\mathcal G_{N+2}|.
\]
The substitution $q=N-p$ gives the exact formula
\begin{equation}\label{common}
 C(N)=\#\{q:\ q,q+2,N-q\text{ are prime}\}.
\end{equation}
In particular if $N\equiv2\pmod3$, then $q=3$ or $N-q=3$, so $C(N)\le2$. In using \eqref{common} one must retain the small exceptional primes.

\subsection{Uniformity in the moving shift}
Theorem~\ref{band} concerns fixed offsets. To apply the method to \eqref{common}, the large prime divisors of $N(N+2)$ must be accounted for. Fix $0<\lambda<1/2$ and take an interval $I=(u,u+H]\subset[\lambda N,(1-\lambda)N]$ with $H\ge N^{1/3+\varepsilon}$. Write $S_N(y;I)$ for the number of integers $x\in I$ such that $x(x+2)(N-x)$ has least prime factor exceeding $y$, and $T_N(I)$ for the number giving three primes. Put
\[
 \mathfrak B(N)=\prod_{\substack{p\mid N(N+2)\\ p\ge5}}\frac{p-2}{p-3}.
\]
\begin{theorem}\label{moving}
Fix $0<\varepsilon<2/3$ and the central interval $I$ above with $H\ge N^{1/3+\varepsilon}$. For even $N$ sufficiently large and $N^\sigma\le y\le\sqrt N$, with $0<\sigma<1/2$,
\begin{equation}\label{tripbound}
 0\le S_N(y;I)-T_N(I)\ll_{\lambda,\varepsilon,\sigma}
 \frac{H\mathfrak B(N)\log(\sqrt N/y)}{\log^4 N}+HN^{-\eta},
 \qquad \eta=\tfrac14\min(\varepsilon,\sigma).
\end{equation}
When $N\equiv2\pmod3$ both counts vanish.
\end{theorem}
\begin{proof}
All three entries exceed $\sqrt N$ and are less than $N$ for large $N$. The forbidden classes modulo $p$ are $0,-2,N$. They occupy one class at two, all three classes at three if $N\equiv2\pmod3$, and two classes at three otherwise. For $p\ge5$ their number $\nu_p(N)$ is two if $p\mid N(N+2)$ and three otherwise.

Mark a divisor in $(y,\sqrt N]$ of one of $x,x+2,N-x$. For each choice take the marked entry itself as the product variable $uv$. Its range has length $H$ and endpoints comparable to $N$. Reversing a half-open interval on the third branch may be handled by taking the corresponding integer endpoints, or by counting with the reversed floor convention. Switching which endpoint is included affects at most two integers, each contributing at most $O(N^{o(1)})$ marks by the divisor bound. This is absorbed by $HN^{-\eta}$. The other two entries are affine functions of $uv$ with leading coefficients $\pm1$. Their forbidden product residues together with zero are obtained by a bijective affine change of the original classes. Thus \eqref{density} holds with $\nu_p(N)$ and $m=1$. The proof of Lemma~\ref{strip} uses only the size of the endpoints and their separation, so the same error holds uniformly. The proof of Theorem~\ref{shallow} now applies for the upper bound with $w=N^\delta$. Indeed for $p\ge5$ the inverse local factor is at most $((1-1/p)(1-3/p))^{-1}$, giving a uniform dimension-four bound. The actual product over $5\le p\le w$ is at most a constant times $\mathfrak B(N)/\log^4 w$ by taking the ratio with the generic factor at each exceptional prime. Summing over the three choices proves \eqref{tripbound}.
\end{proof}

Theorem~\ref{moving} bounds the excess of the candidate count in the central interval. It gives no positive lower bound for the count of prime triples.

\section{Computational checks and limitations}
For $L=4096$ the block contains $5{,}592{,}406$ sliding windows. Table~\ref{num} compares the two sides of \eqref{recover}, before its error term. The scaled true moment is $1.25786$ for every row. Here $b=z_t$ and the quotient uses both $z_t$ and $z_{2t}$.
\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}\hline
$t$ & $\max_n(S_n(b)-T_n)$ & $\av{S_n(b)-T_n}$ & $E(t)$ & Scaled quotient\\\hline
$1/4$ & 21 & 7.37075 & 718.57 & $-1.33147$\\
$1/8$ & 12 & 2.19413 & 208.61 & $-1.23784$\\
$1/16$ & 8 & 0.51555 & 48.54 & $-0.45053$\\
$1/32$ & 4 & 0.13537 & 12.69 & $0.43535$\\\hline
\end{tabular}
\caption{Excess surviving centres and excess unordered pairs per window.}\label{num}
\end{table}

The quotient is negative in three rows and is far from the true moment even in the fourth. This is consistent with the amplification in the proof, and gives no finite-scale evidence of a useful lower bound from differencing. In contrast, at $t=1/32$ the raw average of $\binom{S_n(b)}2$ exceeds the true average of $4408.84$ by about $0.29\%$.

The program \texttt{terminal.py} records the least sieving prime of each centre, verifies the prime pairs by a separate segmented sieve on the integers, and counts windows by prefix sums. It also checks \eqref{loss} for each of 78 primes in $(Z_*e^{-1/2},Z_*]$ at $L=512$. Counting across all windows, the simultaneous-removal correction is $4060$ and the total loss of unordered pairs is $8{,}719{,}302$. Counts of marked divisors are checked directly against their factorization parametrization on 21 small instances. All tests are finite and independent of the analytic proofs.

\paragraph{Remaining question.}
The proof of Theorem~\ref{band} discards the requirement that the marked divisor be prime and replaces a large least-factor condition by a small one. This suffices for an upper bound. Reversing this relaxation in the lower bound of Theorem~\ref{shallow} would be unjustified. In particular the estimates here permit $T=0$ in an interval.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.

\end{document}